\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Probe nonvacuum charge and target leakage in one Fibonacci braid},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\title{Probe nonvacuum charge and target leakage\\in one Fibonacci braid}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We distinguish two charge outcomes in a fixed five-anyon Fibonacci experiment: nonvacuum return of an initially vacuum probe pair and leakage from the total-charge code of a three-anyon target. For the braid \(\sigma_3^{-1}(\sigma_2\sigma_1^2\sigma_2)^n\sigma_3\), we calculate every joint target and probe charge probability in the five-dimensional total-\(\tau\) space. The target leaks with only a fraction \(\phi^{-1}\) of the nonvacuum probe probability, where \(\phi\) is the golden ratio; the remaining fraction \(\phi^{-2}\) retains the target code charge. The calculation covers all integer windings, including exact identity at multiples of five. It uses normalized fusion trees and charge projectors, without assuming a tensor-product partial trace or a thermal error model.
\end{abstract}

\section{The finite braid experiment}

Information in a Fibonacci three-anyon code is stored in the fusion multiplicity of three \(\tau\) charges with fixed total charge \(\tau\) \cite{nayak}. A probe with nontrivial monodromy can entangle its charge with target degrees of freedom. Charge decoherence under interferometric probing and its quantum-trace formulation are established results \cite{bonderson06,bonderson07}. In particular, Eq.~(22) of Ref.~\cite{bonderson06} exhibits the golden-ratio weights \(\phi^{-2}\) and \(\phi^{-1}\) in a two-target-particle example with repeated asymptotic probing. Our purpose is not to introduce those weights or a new interferometry formalism, but to compute the finite charge-resolved experiment specified below. It illustrates why a nonvacuum probe outcome must not in general be identified with target-code leakage.

The Fibonacci charges are \(1,\tau\), with
\[
\tau\times\tau=1+\tau,\qquad 1\times\tau=\tau,\qquad 1\times1=1.
\]
Set
\[
 \phi=\frac{1+\sqrt5}{2},\qquad
 c=\phi^{-1},\qquad d=\phi^{-1/2},
 \qquad c^2+c=1,\quad d^2=c .
\]
We fix the normalized multiplicity-free fusion-tree convention, using the real recoupling matrix and positive-exchange phases
\begin{equation}
 F=F^{\tau\tau\tau}_\tau=
 \begin{pmatrix}c&d\\d&-c\end{pmatrix},\qquad
 R=\operatorname{diag}(r_1,r_\tau),\qquad
 r_1=e^{-4\pi i/5},\quad r_\tau=e^{3\pi i/5}.
\label{eq:FR}
\end{equation}
In particular \(F^\dagger=F=F^{-1}\). The unit associators are trivial, and a one-dimensional associator phase cancels in an exchange recoupled to the exchanged pair and back. All vectors and projectors below are in orthonormal fusion-tree bases.

Take five ordered \(\tau\) objects of total charge \(\tau\). The first three form the target, with first-pair charge \(a\in\{1,\tau\}\) and first-three charge \(x\). The target code is defined by \(x=\tau\). The final pair is the probe, with charge \(y\) initially equal to \(1\). The normalized logical input is
\[
 \alpha |a=1\rangle+\beta|a=\tau\rangle,\qquad
 |\alpha|^2+|\beta|^2=1,
\]
embedded in the five-object space with the vacuum probe. Let \(\sigma_i\) denote the adjacent exchange of objects \(i,i+1\) using \eqref{eq:FR}. For \(n\in\mathbb Z\) apply
\begin{equation}
 U_n=\sigma_3^{-1}(\sigma_2\sigma_1^2\sigma_2)^n\sigma_3,
\label{eq:word}
\end{equation}
with the rightmost operation acting first. Finally measure the commuting projectors onto the two disjoint-region charges \(x,y\).

\begin{theorem}\label{thm:main}
For the experiment \eqref{eq:word}, define
\begin{equation}
 A_n=r_1^{2n},\qquad Q_n=r_\tau^{2n},\qquad
 m_n=c^2 A_n+cQ_n.
\label{eq:amplitude}
\end{equation}
The unnormalized vacuum-probe branch on the same original code basis is \(\operatorname{diag}(1,m_n)\). The joint probabilities are
\begin{align}
 P(x=\tau,y=1)&=|\alpha|^2+|\beta|^2|m_n|^2,\label{eq:vac}\\
 P(x=1,y=\tau)&=c|\beta|^2(1-|m_n|^2),\label{eq:leak}\\
 P(x=\tau,y=\tau)&=c^2|\beta|^2(1-|m_n|^2).\label{eq:surv}
\end{align}
There is no state with \(x=y=1\) in the stipulated total-charge space. Hence the target-charge leakage probability is \(c=\phi^{-1}\) times the nonvacuum probe probability. The full five-object \(U_n\) is identity for \(n\equiv0\pmod5\); otherwise the nonvacuum probability is positive precisely when \(\beta\ne0\).
\end{theorem}

At one winding, \eqref{eq:amplitude} gives \(m_1=-\phi^{-2}\). For the logical basis input \(a=\tau\), the theorem therefore yields
\begin{equation}
 \begin{array}{rcl}
 P(y=\tau)&=&3\phi-4\ \simeq\ 0.8541,\\
 P(x=1,y=\tau)&=&7-4\phi\ \simeq\ 0.5279,\\
 P(x=\tau,y=\tau)&=&7\phi-11\ \simeq\ 0.3262 .
 \end{array}
\label{eq:numerical}
\end{equation}
The last two probabilities sum to the first. For a general logical superposition each displayed probability is multiplied by \(|\beta|^2\).

\section{Five-dimensional fusion trees and charge projectors}

Use the left-associated tree
\[
 ((((\tau_1\tau_2)_a\tau_3)_x\tau_4)_z\tau_5)_\tau .
\]
The possible triples \((a,x,z)\) are exactly
\begin{align*}
 e_1&=(1,\tau,1),&e_2&=(1,\tau,\tau),&e_3&=(\tau,1,\tau),\\
 e_4&=(\tau,\tau,1),&e_5&=(\tau,\tau,\tau).
\end{align*}
Here \(e_i\) denotes the corresponding unit fusion-tree state. If \(a=1\), then \(x=\tau\) and either \(z\) is allowed. If \(a=\tau\), then \(x=1\) forces \(z=\tau\), while \(x=\tau\) allows either \(z\). Each listed path can terminate at the specified total charge \(\tau\). This enumerates the full five-dimensional state space.

Set \(H=FRF\). The adjacent exchange matrices in this comb basis are the following, with indices given in the displayed order:
\begin{center}
\begin{tabular}{c|l|l}
 Generator & \(2\times2\) blocks equal to \(H\) & Scalar entries\\
 \hline
 \(\sigma_1\) & none & \(r_1,r_1,r_\tau,r_\tau,r_\tau\)\\
 \(\sigma_2\) & \((1,4),(2,5)\) & \(r_\tau\) on \(3\)\\
 \(\sigma_3\) & \((3,5)\) & \(r_1,r_\tau,r_\tau\) on \(1,2,4\)\\
 \(\sigma_4\) & \((1,2),(4,5)\) & \(r_\tau\) on \(3\)
\end{tabular}
\end{center}
All entries between distinct blocks are zero. To obtain \(\sigma_2\), fix \(x,z\) and recouple the first triple so that the exchanged pair fuses first; when \(x=1\), that pair must have charge \(\tau\). To obtain \(\sigma_3\), the first pair is treated as the composite charge \(a\) and the recoupling acts at fixed \(a,z\). With \(a=1\), the exchanged pair has charge \(z\); with \(a=\tau,z=1\), it has charge \(\tau\). The nontrivial two-dimensional block is precisely \(a=z=\tau\). The last exchange uses recoupling at fixed \(x\). These constructions follow the usual fusion-path representation \cite{nayak} and implement the stipulated positive-exchange phases.

For the actual measurements, change to the pair tree
\[
 (((\tau_1\tau_2)_a\tau_3)_x(\tau_4\tau_5)_y)_\tau .
\]
In the same order of allowed triples, replacing \(z\) by \(y\), its orthonormal vectors are
\begin{align}
 g_1&=ce_1+de_2,&g_2&=de_1-ce_2,&g_3&=e_3,\notag\\
 g_4&=ce_4+de_5,&g_5&=de_4-ce_5.
\label{eq:pairtree}
\end{align}
Indeed, at \(x=\tau\) this recouples the triple \((x,\tau_4,\tau_5)\) with total \(\tau\), giving the matrix \(F\). At \(x=1\) the remaining pair must have charge \(\tau\), giving a one-dimensional reassociation whose phase may be chosen as above. The actual input is \(\alpha g_1+\beta g_4\).

Writing \(P_{x,y}\) for the joint charge projectors, we have
\begin{equation}
 \begin{split}
 P_{\tau,1}&=|g_1\rangle\langle g_1|+|g_4\rangle\langle g_4|,\\
 P_{1,\tau}&=|g_3\rangle\langle g_3|,\\
 P_{\tau,\tau}&=|g_2\rangle\langle g_2|+|g_5\rangle\langle g_5|.
 \end{split}
\label{eq:projectors}
\end{equation}
They are mutually orthogonal and sum to \(I_5\). The marginal projectors for \(x\) and \(y\) are obtained by summing \eqref{eq:projectors} over the other charge, so these two measurements commute. Notice that the probe-nonvacuum projector has rank three, while the target-leakage projector has rank one. The Born probabilities use squared norms of normalized fusion-state projections; no extra quantum dimension factors appear in these particular fixed-total-charge norms.

\section{Exact middle winding}

Let \(B=\sigma_2\sigma_1^2\sigma_2\). We compute this word in the actual five-object representation, before making the effective composite-charge reduction. The braid relation gives
\begin{equation}
 \sigma_1^2 B
 =\sigma_1(\sigma_1\sigma_2\sigma_1)\sigma_1\sigma_2
 =(\sigma_1\sigma_2)^3.
\label{eq:central}
\end{equation}
On either of the two-dimensional sectors with first-three total \(x=\tau\) and fixed \(z\), the first two generators are \(R\) and \(H\). Put
\[
 \zeta=e^{i\pi/5},\qquad r_1=\zeta^6,\qquad r_\tau=\zeta^3,\qquad
 q=r_1/r_\tau=\zeta^3 .
\]
Then \(q+q^{-1}=-c\) and \(\zeta^5=-1\). Directly from \eqref{eq:FR},
\begin{align*}
 \operatorname{Tr}(RH)
 &=c^2(r_1^2+r_\tau^2)+2c r_1r_\tau\\
 &=r_1r_\tau(-c^3+2c)=r_1r_\tau,
 &\det(RH)&=(r_1r_\tau)^2 .
\end{align*}
The last trace equality uses \(c^3=2c-1\). Thus \(J=RH/(r_1r_\tau)\) has both trace and determinant equal to one. Cayley--Hamilton gives \(J^2-J+I=0\), and hence \(J^3=-I\). It follows that
\[
 (RH)^3=-(r_1r_\tau)^3I=r_1^2I.
\]
Equation \eqref{eq:central} now shows that \(B\) is diagonal with entries \(1,r_1^2/r_\tau^2=r_\tau^2\) on each \(x=\tau\) block. On the one-dimensional \(x=1\) block, both middle generators are \(r_\tau\), so \(B=r_\tau^4=r_1^2\). Restoring the full comb basis,
\begin{equation}
 B=\operatorname{diag}(1,1,r_1^2,r_\tau^2,r_\tau^2).
\label{eq:B}
\end{equation}

This calculation fixes the coherent winding phase and verifies the middle braid as the effective winding around the composite first pair. Both \(B\) and \(\sigma_3\) preserve the first-pair charge \(a\). In the \(a=1\) sector, \(B=I\), so the full conjugated word \(U_n\) is identity for every \(n\). The other sector is the actual three-dimensional subspace of the five-object representation spanned by \(e_3,e_4,e_5\). It may be considered as the four effective charges \(a,\tau_3,\tau_4,\tau_5\), all equal to \(\tau\), with overall charge \(\tau\). No independent tensor factor has been added by this reduction.

\section{Rank-one calculation and proof of the theorem}

Define the unit vector \(v=\sigma_3^\dagger e_3\). On the \(a=\tau\) sector, equation \eqref{eq:B} gives for every signed integer \(n\)
\begin{equation}
 U_n=Q_n I+(A_n-Q_n)|v\rangle\langle v|.
\label{eq:rank}
\end{equation}
The formula follows by conjugating the exact diagonal winding power; it includes coincidence of the two phases, when the rank-one term vanishes.

The vector \(v\) lies in \(\operatorname{span}(e_3,e_5)\) because the only mixing block of \(\sigma_3\) in this sector is \(H\) on these indices. Its off-diagonal entry is \(cd(r_1-r_\tau)\). Since
\[
 |r_1-r_\tau|^2=2-(q+q^{-1})=2+c=\phi^2,
\]
the squared \(e_5\)-component of \(v\) is \(d^2=c\), and the squared \(e_3\)-component is \(1-c=c^2\). Reexpressing in the actual pair tree \eqref{eq:pairtree} gives the weights
\begin{equation}
 |\langle g_3,v\rangle|^2=c^2,\qquad
 |\langle g_4,v\rangle|^2=c^2,\qquad
 |\langle g_5,v\rangle|^2=c^3.
\label{eq:weights}
\end{equation}
Here the \(e_5\)-component contributes with factors \(d^2\) and \(c^2\) to \(g_4,g_5\) respectively. The weights sum to one.

The vacuum input in this sector is \(g_4\). Its vacuum amplitude after the braid is, by \eqref{eq:rank} and \eqref{eq:weights},
\[
 \langle g_4,U_ng_4\rangle
 =Q_n+(A_n-Q_n)c^2
 =c^2 A_n+cQ_n=m_n.
\]
Together with the unchanged \(a=1\) branch \(g_1\), this gives the diagonal vacuum operator of Theorem~\ref{thm:main}. For \(j=3,5\), orthogonality to \(g_4\) eliminates the identity term in \eqref{eq:rank}. The transition probabilities from \(g_4\) to these states are therefore
\begin{equation}
 |\langle g_3,U_ng_4\rangle|^2=c^4|A_n-Q_n|^2,\qquad
 |\langle g_5,U_ng_4\rangle|^2=c^5|A_n-Q_n|^2 .
\label{eq:two}
\end{equation}
Since \(|A_n|=|Q_n|=1\) and \(c+c^2=1\), the exact missing vacuum probability is
\begin{equation}
 1-|m_n|^2=c^3|A_n-Q_n|^2 .
\label{eq:missing}
\end{equation}
Combining \eqref{eq:two} and \eqref{eq:missing} gives factors \(c,c^2\) for the two distinct nonvacuum outcomes; the identities hold also when the right-hand side vanishes.

For the general superposition, there is no transfer from \(g_1\) to a nonvacuum state. Each probability in \eqref{eq:two} is thus multiplied by \(|\beta|^2\). In the vacuum outcome, the \(\alpha g_1\) and \(\beta m_ng_4\) components are orthogonal, so their squared norms add rather than interfere in the outcome probability. The joint projectors of \eqref{eq:projectors} now give exactly \eqref{eq:vac}--\eqref{eq:surv}.

For all integer \(n\), the phases \(A_n,Q_n\) are fifth roots of unity. Their ratio is \((\zeta^{-4})^n\), which equals one precisely for \(n\equiv0\bmod5\). At these windings \(B^n=I_5\) by \eqref{eq:B}, so \(U_n=I_5\) on the entire Hilbert space. Otherwise \eqref{eq:missing} is positive, and hence the total nonvacuum probability is nonzero exactly if \(\beta\ne0\). This completes the theorem.

For one winding, note \(\phi=\zeta-\zeta^4\), so \(\phi\zeta^6=\zeta^7-1=-\zeta^2-1\). Equation \eqref{eq:amplitude} then becomes \(m_1=c^2(\zeta^2+\phi\zeta^6)=-c^2\). Using \(\phi^2=\phi+1\) gives \(1-c^4=3\phi-4\), \(c(1-c^4)=7-4\phi\), and \(c^2(1-c^4)=7\phi-11\), as in \eqref{eq:numerical}.

Consistent rephasing of the fusion-tree vertices conjugates the representation and transforms its projectors together, leaving all squared projection norms invariant. Conjugating the stipulated chirality conjugates the amplitudes and leaves these probabilities the same.

\section{Interpretation and limits}

The missing vacuum probability \(1-|m_n|^2\) for the \(a=\tau\) input is a probe statistic. It is not the full probability of target-charge leakage: the nonvacuum probe outcome includes a nonzero surviving target-code component. This conclusion was obtained by projecting onto the actual five-object charge sectors, not by inventing independent Hilbert spaces for the target and probe. It is consistent with the general distinction between standard and quantum traces, including their dimension factors and nonfactorizing anyon charge spaces, in Ref.~\cite{bonderson07}.

Retention of the target charge does not imply faithful logical recovery. The target can remain correlated with the probe, and a nonvacuum outcome may condition the logical state. Nothing in this calculation chooses an ordinary tensor-product reduced channel, a physical probe removal path, or an arbitrary logical recovery map. It is solely a charge-probability result for the specified finite braid and vacuum initial probe. The previously known golden weights in Ref.~\cite{bonderson06} are not claimed as novel; here they arise from the exact projectors for a different finite experiment.

No thermal creation or diffusion probability, rate of braid events, effective Hamiltonian, control protocol, hardware implementation or fault-tolerance threshold is inferred.

\paragraph{Acknowledgment.} AI assistance was used in mathematical exploration, drafting, and exact algebraic verification. The author is responsible for assessment of the stated model, proof and scope. \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X.

\end{document}